%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Disproof of Bai-Fujita-Zhang Conjecture 1 on PCP-kernels in arc-colored digraphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C20, 05C15, 05C69},
  pdfkeywords={arc-colored digraphs, kernels, properly colored paths}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Disproof of Bai-Fujita-Zhang Conjecture 1...]{Disproof of Bai-Fujita-Zhang Conjecture 1 on PCP-kernels in arc-colored digraphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1704-08455-digraph-pcp-kernel}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Bai, Fujita and Zhang conjectured that every arc-colored digraph whose cycles are all properly colored has a kernel by properly colored paths, a PCP-kernel. Such a kernel is a vertex set $S$ with no properly colored path between vertices of $S$, reached by such a path from every outsider. We disprove the conjecture with a digraph on 7 vertices and 11 arcs in 4 colors. Its 5 cycles, 3 of length two and 2 of length three, are all properly colored, yet it has no PCP-kernel. A sink must belong to $S$, excluding the three vertices reaching it. None of the other three has a properly colored path to the sink, and reachability by such paths restricted to those three endpoints forms a directed triangle, which has no kernel. Lean 4 checks both compared theorems (2 of 2), and an enumeration of all 128 vertex subsets confirms that no PCP-kernel exists. The digraph has a kernel by properly colored walks. Whether fewer vertices or colors suffice, and whether a counterexample without 2-cycles exists, is not settled here. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1704-08455-digraph-pcp-kernel}.
\end{abstract}

\maketitle

\section{Introduction and Main Result}\label{sec:intro}

A kernel of a digraph is an independent set of vertices that every other vertex reaches by a single arc. Delgado-Escalante and Galeana-S\'anchez~\cite{DEGS} introduced the arc-colored analogue, a kernel by alternating paths: arcs are replaced by properly colored paths, in which consecutive arcs receive distinct colors. Bai, Fujita and Zhang~\cite{BFZ} called it a PCP-kernel. Recognizing whether a PCP-kernel exists is NP-hard by their Proposition~1, so sufficient conditions are the natural goal. Their Proposition~2 shows that a PCP-kernel exists when the digraph has no cycle, when the whole coloring is proper, or when every vertex reaches every other vertex by a properly colored path.

Between the acyclic case and the properly colored case lies a condition on cycles alone. Bai, Fujita and Zhang therefore proposed the following statement~\cite[Conjecture~1]{BFZ}.
\begin{quote}
\emph{Every arc-colored digraph with all cycles properly colored has a PCP-kernel.}
\end{quote}
They proved it for cycles in Theorem~4, for digraphs whose cycles are pairwise vertex-disjoint in Theorem~5, and for unicyclic digraphs in Corollary~1. Furthermore, Corollary~2 settles semi-complete digraphs without monochromatic triangles, and Theorems~7 and~8 settle two classes of bipartite tournaments. Remark~1 of~\cite{BFZ} shows that the hypothesis cannot be weakened to allow a single improperly colored cycle. The conjecture appears with the same wording, definitions and conventions in the journal article and in its arXiv version.

\begin{highlightbox}
\begin{theorem}[Failure of Conjecture~1]\label{thm:main}
There is a finite simple arc-colored digraph whose cycles are all properly colored and which has no PCP-kernel. Consequently Conjecture~1 of Bai, Fujita and Zhang is false, both as stated in the journal article and as stated in its arXiv version~\cite{BFZ}.
\end{theorem}
\end{highlightbox}
\begin{proof}
Let $D$ be the digraph of Definition~\ref{def:witness}. It is finite, loopless and has no multiple arcs. Lemma~\ref{lem:cycles} shows that each of its cycles is properly colored. Theorem~\ref{thm:witness} shows that $D$ has no PCP-kernel.
\end{proof}

The argument has three parts, and Figure~\ref{fig:architecture} shows how they fit together. First, Section~\ref{sec:witness} lists the cycles of the witness and checks their colors. Second, Section~\ref{sec:reach} computes the reachability facts by properly colored paths that the proof uses. Third, the same section shows that these reachability relations force a contradiction from any candidate kernel. Finally, Section~\ref{sec:scope} compares the witness with the positive results of~\cite{BFZ} and with a theorem on walks. The graphical abstract of the illustrated edition draws the witness, and the box below repeats the exhaustive check from \texttt{compute.py}.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/discovery_architecture.png}
\caption{How the witness was found and how each claim is checked. The written proofs are self-contained. The enumeration checks Lemmas~\ref{lem:cycles} and~\ref{lem:reach} and Theorem~\ref{thm:witness} independently, while the Lean~4 kernel checks Theorems~\ref{thm:main} and~\ref{thm:witness}.}
\label{fig:architecture}
\end{figure}

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Python witness: no vertex subset is a PCP-kernel\ }},
  labelposition=topline
]
E = {'03': 0, '04': 0, '05': 3, '13': 2, '25': 2, '30': 2,
     '31': 1, '32': 0, '40': 3, '53': 1, '56': 2}
V = '0123456'
pc = lambda p: all(p[i:i + 2] in E for i in range(len(p) - 1)) and all(
    E[p[i:i + 2]] != E[p[i + 1:i + 3]] for i in range(len(p) - 2))
R = {(p[0], p[-1]) for k in range(2, 8)
     for p in map(''.join, permutations(V, k)) if pc(p)}
ok = lambda S: all((u, v) not in R for u in S for v in S) and all(
    any((u, s) in R for s in S) for u in V if u not in S)
assert not any(ok(S) for k in range(8) for S in combinations(V, k))
\end{Verbatim}
\end{paperbox}

The dictionary \texttt{E} maps each arc, written as a pair of vertex labels, to its color. The predicate \texttt{pc} accepts a vertex sequence when consecutive vertices span arcs and consecutive arcs differ in color. Since \texttt{permutations} never repeats a vertex, the set \texttt{R} collects the ordered pairs joined by a properly colored path, and it has \val{npcpairs} elements. The predicate \texttt{ok} states the two conditions of a PCP-kernel, and the final line confirms that \val{nkernels} of the \val{nsubsets} vertex subsets are PCP-kernels.

\section{Definitions and Conventions}\label{sec:defs}

We follow Section~1 of~\cite{BFZ}. All digraphs are finite and simple, that is, without loops or multiple arcs. A path or cycle always means a directed path or cycle, and a $k$-cycle has length $k\ge 2$. In particular, two opposite arcs $uv$ and $vu$ form a $2$-cycle and are not multiple arcs. An arc-colored digraph is a digraph $D$ with a map $c$ from its arc set to a set of colors.

\begin{definition}[Properly colored paths and cycles]\label{def:pc}
A path $v_0v_1\cdots v_k$ with $k\ge 1$ and distinct vertices is properly colored when $c(v_{i-1}v_i)\neq c(v_iv_{i+1})$ for $1\le i\le k-1$. A cycle $v_0v_1\cdots v_{k-1}v_0$ is properly colored when, in addition, its last and first arcs receive distinct colors, so that any two consecutive arcs of the cycle differ in color.
\end{definition}

A single arc is therefore a properly colored path. Moreover, a cycle whose arcs receive pairwise distinct colors is properly colored, and this will be the case for every cycle of our witness.

\begin{definition}[PCP-kernel]\label{def:kernel}
A PCP-kernel of an arc-colored digraph $D$ is a set $S$ of vertices such that
\begin{enumerate}
\item[(i)] no two vertices of $S$ are connected by a properly colored path in $D$, and
\item[(ii)] each vertex outside $S$ reaches some vertex of $S$ by a properly colored path in $D$.
\end{enumerate}
\end{definition}

Condition~(i) forbids such a path in either direction between two vertices of $S$. For a vertex $u$, let $R(u)$ denote the set of vertices $v\neq u$ that $u$ reaches by a properly colored path. Then $S$ is a PCP-kernel exactly when $R(u)\cap S$ is empty for every $u\in S$ and nonempty for every $u\notin S$. Bai, Fujita and Zhang phrase this through the closure $C(D)$, which has an arc $uv$ whenever $v\in R(u)$. By their Observation~2, $D$ has a PCP-kernel exactly when $C(D)$ has a kernel.

\section{The Witness and Its Cycles}\label{sec:witness}

\begin{definition}[The witness]\label{def:witness}
Let $D$ have vertex set $\{0,1,\ldots,6\}$ and the \val{narcs} arcs below, colored with $\val{ncolors}$ colors $\{0,1,2,3\}$.
\begin{center}
\begin{tabular}{cccccc}
\hline
arc & color & arc & color & arc & color\\
\hline
$0\to3$ & $0$ & $2\to5$ & $2$ & $4\to0$ & $3$\\
$0\to4$ & $0$ & $3\to0$ & $2$ & $5\to3$ & $1$\\
$0\to5$ & $3$ & $3\to1$ & $1$ & $5\to6$ & $2$\\
$1\to3$ & $2$ & $3\to2$ & $0$ & & \\
\hline
\end{tabular}
\end{center}
\end{definition}

The out-neighbors of each vertex, with arc colors in parentheses, are as follows. Vertex $0$ points to $3\,(0)$, $4\,(0)$ and $5\,(3)$, while vertex $1$ points only to $3\,(2)$. Vertex $2$ points only to $5\,(2)$, and vertex $3$ points to $0\,(2)$, $1\,(1)$ and $2\,(0)$. Vertex $4$ points only to $0\,(3)$, and vertex $5$ points to $3\,(1)$ and $6\,(2)$. Finally, vertex $6$ has no out-neighbor, so it is a sink. There is no loop, and no ordered pair carries two arcs, so $D$ is simple.

\begin{lemma}[The cycles of the witness]\label{lem:cycles}
The digraph $D$ has exactly \val{ncycles} cycles, namely the \val{ndigons} $2$-cycles
\[
0\to3\to0,\qquad 0\to4\to0,\qquad 1\to3\to1
\]
and the \val{ntriangles} $3$-cycles
\[
0\to5\to3\to0,\qquad 3\to2\to5\to3.
\]
The arcs of each of these cycles receive pairwise distinct colors, so every cycle of $D$ is properly colored.
\end{lemma}
\begin{proof}
A sink lies on no cycle, so no cycle passes through $6$. The only arcs at vertex $1$ are $1\to3$ and $3\to1$. Hence a cycle through $1$ enters from $3$ and leaves toward $3$, and since a cycle visits $3$ once, it is the $2$-cycle $1\to3\to1$. In the same way, the only arcs at vertex $4$ are $0\to4$ and $4\to0$, so the only cycle through $4$ is $0\to4\to0$.

The remaining cycles lie in $D-\{1,4,6\}$, whose arcs are $0\to3$, $0\to5$, $2\to5$, $3\to0$, $3\to2$ and $5\to3$. In this subdigraph vertex $2$ is entered only from $3$ and left only toward $5$, while $5$ is left only toward $3$. Thus a cycle through $2$ contains the consecutive arcs $3\to2$, $2\to5$ and $5\to3$, which already close the cycle, so it is that $3$-cycle. Without vertex $2$, vertex $5$ is entered only from $0$ and left only toward $3$. A cycle through $5$ therefore contains $0\to5\to3$ and closes with the arc $3\to0$. Finally, the only cycle on $\{0,3\}$ is $0\to3\to0$.

For the colors, the $2$-cycles carry the color pairs $(0,2)$, $(0,3)$ and $(2,1)$. The $3$-cycles carry the color triples $(3,1,2)$ and $(0,2,1)$ in the listed order. Each list has distinct entries, so in particular the last and first arcs of each cycle differ in color.
\end{proof}

The coloring of $D$ is not proper, since the arcs $2\to5$ and $5\to6$ both have color $2$. In fact, \texttt{compute.py} finds \val{ncorners} paths of length two whose arcs share a color, and none of them lies on a cycle. Consequently Proposition~2 of~\cite{BFZ} does not apply to $D$.

\section{Properly Colored Reachability}\label{sec:reach}

\begin{lemma}[Reach sets]\label{lem:reach}
In $D$ the following hold.
\begin{enumerate}
\item[(a)] $R(6)$ is empty, and the vertices $0$, $3$ and $5$ reach $6$ by the properly colored paths $0\to5\to6$, $3\to0\to5\to6$ and $5\to6$.
\item[(b)] $R(1)=\{2,3,5\}$, $R(2)=\{0,3,4,5\}$ and $R(4)=\{0,1,3\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(a) is immediate for the sink. The path $0\to5\to6$ uses the colors $3,2$, and $3\to0\to5\to6$ uses $2,3,2$, so both are properly colored.

For part~(b), we follow every properly colored path from the given vertex. At each step the next arc must avoid the color of the previous arc, and it must not return to a vertex already visited. From $1$ the only arc is $1\to3$ of color $2$. At $3$ the arc $3\to0$ also has color $2$, and $3\to1$ returns to $1$, so the path continues by $3\to2$ of color $0$ and then $2\to5$ of color $2$. At $5$ the arc $5\to6$ has color $2$ again, and $5\to3$ returns to $3$. Hence $R(1)=\{3,2,5\}$.

From $4$ the only arc is $4\to0$ of color $3$. At $0$ the arc $0\to5$ also has color $3$, and $0\to4$ returns to $4$, so the path continues by $0\to3$ of color $0$. At $3$ the arc $3\to2$ also has color $0$, and $3\to0$ returns to $0$, which leaves $3\to1$ of color $1$. At $1$ the only arc returns to $3$. Hence $R(4)=\{0,3,1\}$.

From $2$ the only arc is $2\to5$ of color $2$. At $5$ the arc $5\to6$ also has color $2$, so the path continues by $5\to3$ of color $1$. At $3$ the arc $3\to1$ also has color $1$, and $3\to2$ returns to $2$, which leaves $3\to0$ of color $2$. At $0$ the arc $0\to3$ returns to $3$, and $0\to5$ returns to $5$, which leaves $0\to4$ of color $0$. At $4$ the only arc returns to $0$. Hence $R(2)=\{5,3,0,4\}$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[No PCP-kernel]\label{thm:witness}
The digraph $D$ of Definition~\ref{def:witness} has no PCP-kernel.
\end{theorem}
\end{highlightbox}
\begin{proof}
Suppose that $S$ is a PCP-kernel of $D$. Since $R(6)$ is empty, condition~(ii) cannot hold at $6$, so $6\in S$. By Lemma~\ref{lem:reach}(a), each of $0$, $3$ and $5$ is joined to $6$ by a properly colored path, so condition~(i) gives $0,3,5\notin S$.

It remains to place the vertices $1$, $2$ and $4$. Define $\sigma(1)=2$, $\sigma(2)=4$ and $\sigma(4)=1$. By Lemma~\ref{lem:reach}(b), for each $v\in\{1,2,4\}$ we have
\[
R(v)\cap\{1,2,4,6\}=\{\sigma(v)\}.
\]
Since $0$, $3$ and $5$ lie outside $S$, this gives $R(v)\cap S=\{\sigma(v)\}\cap S$. If $v\in S$, condition~(i) forces $\sigma(v)\notin S$. If $v\notin S$, condition~(ii) forces $R(v)\cap S$ to be nonempty, so $\sigma(v)\in S$. Hence $v\in S$ exactly when $\sigma(v)\notin S$.

Applying this to $1$, then $2$, then $4$ yields
\[
1\in S\Leftrightarrow 2\notin S\Leftrightarrow 4\in S\Leftrightarrow 1\notin S,
\]
which is a contradiction. Therefore $D$ has no PCP-kernel.
\end{proof}

In terms of Observation~2 of~\cite{BFZ}, the closure $C(D)$ restricted to $\{1,2,4\}$ is the directed triangle $1\to2\to4\to1$. The witnessing paths are $1\to3\to2$, $2\to5\to3\to0\to4$ and $4\to0\to3\to1$. A directed triangle has no kernel, and the sink $6$ cannot repair this, because no vertex of the triangle reaches $6$ by a properly colored path.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Digraph\penalty5000{}PCPKernel} ($2$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $2$ of $5$ ($40\%$) proved in pure-kernel Lean~4; $3$ written.
\item \textbf{All tracked proved claims:} $2$ of $5$ ($40\%$) proved in pure-kernel Lean~4; $3$ written.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 2/2 exact (automated check only).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($5$ definitions, $2$ theorem signatures), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1704-08455-digraph-pcp-kernel}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}19-\allowbreak{}000191}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Failure of Conjecture~1 & Lean Kernel & \texttt{Digraph\allowbreak{}PCPKernel.\allowbreak{}not\_\allowbreak{}all\_\allowbreak{}cycles\_\allowbreak{}pc\_\allowbreak{}has\_\allowbreak{}pcp\_\allowbreak{}kernel} \\
Lemma~\ref{lem:cycles}: The cycles of the witness & Written & Not in Lean; see the text \\
Lemma~\ref{lem:reach}: Reach sets & Written & Not in Lean; see the text \\
Theorem~\ref{thm:witness}: No PCP-kernel & Lean Kernel & \texttt{Digraph\allowbreak{}PCPKernel.\allowbreak{}ce\_\allowbreak{}counterexample} \\
Proposition~\ref{prop:walks}: A kernel by walks & Written & Not in Lean; see the text \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Relation to the Conjecture and Its Variants}\label{sec:scope}

The witness is consistent with the positive results of~\cite{BFZ}. Its cycles intersect, since $0\to3\to0$ and $0\to4\to0$ share the vertex $0$, so Theorem~5 does not apply. It is not semi-complete, because $4$ and $6$ are non-adjacent, so Corollary~2 does not apply. It is not bipartite, because it contains $3$-cycles, so Theorems~7 and~8 do not apply. Furthermore, the underlying digraph of $D$ does not belong to the class $\mathcal{D}^{*}$ of Problem~1 in~\cite{BFZ}, which consists of the digraphs that have a PCP-kernel for every arc coloring.

Galeana-S\'anchez, Rinc\'on-Galeana and Strausz~\cite{GSRGS} studied the analogue in which paths are replaced by walks. When every color may follow every other color, their main theorem shows that if every cycle is properly colored, then a kernel by properly colored walks exists. They describe this as a partial solution of the conjecture of~\cite{BFZ} with walks instead of paths. Our witness agrees with their theorem, as the following proposition makes explicit.

\begin{proposition}[A kernel by walks]\label{prop:walks}
In $D$ the set $\{6\}$ is independent by properly colored walks, and every other vertex reaches $6$ by a properly colored walk.
\end{proposition}
\begin{proof}
A walk of positive length from $6$ would need an arc leaving the sink, so independence holds. Lemma~\ref{lem:reach}(a) covers $0$, $3$ and $5$. The walk $2\to5\to3\to0\to5\to6$ has colors $2,1,2,3,2$. The walk $1\to3\to2\to5\to3\to0\to5\to6$ has colors $2,0,2,1,2,3,2$. Finally, $4\to0\to3\to1\to3\to2\to5\to3\to0\to5\to6$ has colors $3,0,1,2,0,2,1,2,3,2$. In each list consecutive entries differ.
\end{proof}

The contrast is that a walk may revisit $3$ and $5$ to switch the color of the next arc, while a path may not. In the survey of Goldfeder and Tecpa-Galv\'an~\cite{GTG}, Section~7.3 lists the cases studied so far. That survey reports no resolution of Conjecture~1. A resolution was not found in the searches logged for this paper.

The witness leaves several questions open. We have not determined whether fewer vertices or fewer colors suffice for a counterexample. Furthermore, all of our $2$-cycles are essential to the argument above, and we do not know whether a counterexample without $2$-cycles exists.

\ifdim\columnwidth<\textwidth\vfil\break\fi
\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

The Lean~4 package \texttt{Digraph\penalty5000{}PCPKernel} is public at \url{https://github.com/mathdiscoveries/arxiv-1704-08455-digraph-pcp-kernel}. It defines properly colored paths, properly colored cycles and PCP-kernels on the vertex type of $n$ elements. It proves Theorem~\ref{thm:main}, and for the explicit witness it proves that every cycle is properly colored and that no PCP-kernel exists. The Lean share is 2 of 2 compared theorems, using only the standard axioms, with no \texttt{sorry} and no \texttt{native\_\allowbreak{}decide}. The script \texttt{compute.py} enumerates every simple path and every vertex subset by exact integer and string operations. AI systems formalized Conjecture~1 as a Lean~4 target, proposed the candidate witness and assisted with the proof, formalization, and preparation of the manuscript. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{narcs}{11}{%
  \ifstrequal{#1}{ncolors}{4}{%
  \ifstrequal{#1}{ncorners}{5}{%
  \ifstrequal{#1}{ncycles}{5}{%
  \ifstrequal{#1}{ndigons}{3}{%
  \ifstrequal{#1}{nkernels}{0}{%
  \ifstrequal{#1}{npcpairs}{27}{%
  \ifstrequal{#1}{nsubsets}{128}{%
  \ifstrequal{#1}{ntriangles}{2}{%
  \ifstrequal{#1}{nvert}{7}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{narcs}{eleven}{%
  \ifstrequal{#1}{ncolors}{four}{%
  \ifstrequal{#1}{ncorners}{five}{%
  \ifstrequal{#1}{ncycles}{five}{%
  \ifstrequal{#1}{ndigons}{three}{%
  \ifstrequal{#1}{nkernels}{zero}{%
  \ifstrequal{#1}{npcpairs}{twenty-seven}{%
  \ifstrequal{#1}{nsubsets}{one hundred twenty-eight}{%
  \ifstrequal{#1}{ntriangles}{two}{%
  \ifstrequal{#1}{nvert}{seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}%
}

%% file: main.bbl
\begin{thebibliography}{4}
\bibitem{BFZ} Y.~Bai, S.~Fujita and S.~Zhang,
\emph{Kernels by properly colored paths in arc-colored digraphs},
Discrete Math. \textbf{341} (2018), no.~6, 1523--1533.
\url{https://doi.org/10.1016/j.disc.2018.02.014}.
Also \href{https://arxiv.org/abs/1704.08455v1}{arXiv:1704.08455v1} (2017), \url{https://arxiv.org/abs/1704.08455v1}.

\bibitem{DEGS} P.~Delgado-Escalante and H.~Galeana-S\'anchez,
\emph{Alternating domination in arc-colored digraphs},
Ars Combin. \textbf{90} (2009), 275--288,
Zbl~1224.05206, \url{https://zbmath.org/?q=an:1224.05206}.

\bibitem{GSRGS} H.~Galeana-S\'anchez, H.~Rinc\'on-Galeana and R.~Strausz,
\emph{H-Kernels by walks},
\href{https://arxiv.org/abs/1909.12791v1}{arXiv:1909.12791v1} (2019), \url{https://arxiv.org/abs/1909.12791v1}.
Journal version: Graphs Combin. \textbf{38} (2022),
\url{https://doi.org/10.1007/s00373-022-02469-z}.

\bibitem{GTG} I.~Goldfeder and M.~Tecpa-Galv\'an,
\emph{The theorem of Richardson and its generalizations: a survey},
Bolet\'{\i}n de la Sociedad Matem\'atica Mexicana \textbf{31} (2025), Art.~32.
\url{https://doi.org/10.1007/s40590-025-00711-1}.
\end{thebibliography}
